\documentclass[12pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title{Sphere-of-influence representations\\ of $K_9-K_2$, $K_9-2K_2$ and $K_9-3K_2$}
\author{S\'andor Boz\'oki, Mih\'aly Mark\'ot, D\'avid Papp}\date{}
\begin{document}
\maketitle
\begin{abstract}
We study nine points in the Euclidean plane and the sphere-of-influence graphs they generate, in both the open and the closed convention.

The first two are sets of nine explicit discs, whose graph has exactly $35$ and $34$ edges, the latter's two missing edges being disjoint.

The third is an explicit one-parameter family, valid for every parameter in an open range: three influence radii are fixed at one and the other six grow without bound, and exactly three pairwise disjoint pairs fail to be adjacent. Its relative gaps tend to zero while its absolute gaps tend to one. On the scale of the unit discs the central region left uncovered by the six outer discs converges to a regular hexagon of inradius one half.

Finally, for the third configuration we show that deformation of the outer hexagon cannot make all absolute gaps vanish while the inner triangle stays fixed and all six outer centres escape to infinity with their inner adjacencies intact.
\end{abstract}

\section{Literature review}
The sphere-of-influence graph (SIG) was introduced by Toussaint~\cite{Toussaint1980} as a geometric model for the primal sketch of a dot pattern, and it was placed among the other proximity graphs of computational geometry in the two surveys \cite{Toussaint1988prox,Toussaint2014}. For a finite point set, the sphere of influence of a point is the largest disc centred there that contains no other point of the set in its interior, and two points are joined when their spheres of influence meet. The open and the closed conventions differ only in whether tangency creates an edge; most results below hold in both.

Early structural results are due to Harary, Jacobson, Lipman and McMorris~\cite{Harary1993}, who observed that every tree is an induced subgraph of a SIG and stated several problems that remain open, among them the characterisation of the graphs realizable as SIGs. Cliques are of particular interest because a SIG need not be planar: it can contain a complete subgraph whose edges cross. It is known that $K_8$ is a SIG, and K\'ezdy and Kubicki~\cite{KezdyKubicki} showed that $K_{12}$ is not a closed SIG. The status of $K_9$, $K_{10}$ and $K_{11}$ in the plane is, to the best of our knowledge, undecided; on the sphere, Kubicka and Kubicki~\cite{Kubicka2004} proved that $K_9$ is realizable.

The number of edges of a planar SIG is linear in the number of vertices. Avis and Horton~\cite{AvisHorton1985} answered Toussaint's question affirmatively with the constant $29$, and the bound was successively improved by Bateman and Erd\H{o}s~\cite{BatemanErdos}, by Michael and Quint~\cite{MichaelQuint1994} with the value $17.5$, by Soss~\cite{Soss1999} with $15$, and most recently by Ismailescu, Kim and Park~\cite{Ismailescu2020} with $14.5$. Toussaint conjectured $9n$, which is still open. The relation between edge density and clique size is clarified in~\cite{MichaelQuint1994}: for any metric space the clique number is bounded over the class of closed SIGs if and only if the number of edges is linear in the number of vertices. In higher dimensions, Guibas, Pach and Sharir~\cite{GuibasPachSharir} proved an upper bound of $5^dn$ edges in $\R^d$.

Changing the metric alters the picture. Michael and Quint~\cite{MichaelQuint1999} studied SIGs in arbitrary metric spaces. Boyer, Lister and Shader~\cite{Boyer2000} and Michael and Quint~\cite{MichaelQuint2002} considered the $\ell_\infty$ norm, where the resulting graph parameter, the SIG-dimension, is analogous to boxicity; every graph without isolated vertices is a SIG in that metric for all sufficiently high dimensions. Progress on the SIG-dimension is reported in~\cite{KumarSingh2016,KumarSingh,Kubicki2019}. For the $\ell_p$ metrics the embeddability question has recently been settled in part: it is affirmative for $p=\infty$, negative for every finite $p$, and Jabuka and collaborators~\cite{Jabuka2025} proved that for $p=1$ the decision problem is (promise) NP-complete.

Finally, the SIG has found use beyond graph theory. An $O(n\log n)$ algorithm for computing it from a point set goes back to Bentley and Ottmann, as noted in~\cite{Toussaint2014}, and Marin, Ohrhallinger and Wimmer~\cite{Marin2024} employ the SIG and its variants for parameter-free connectivity of point clouds. Our contribution is different in kind: we do not decide the realizability of $K_9$ in the plane, but exhibit an explicit one-parameter family of nine discs realizing $K_9-3K_2$ and a numerical certificate of nine discs realizing $K_9-2K_2$, that is, $34$ of the $36$ possible edges.

\section{Two notions of approximation}
For a finite set $S\subset\R^2$ of distinct points, let
\[
 r(p)=\min_{q\in S\setminus\{p\}}\norm{p-q}.
\]
The open sphere-of-influence graph joins $p$ and $q$ precisely when their open discs of radii $r(p)$ and $r(q)$ intersect. The closed version allows tangency. Writing $d=\norm{p-q}$, define the signed gap and its relative counterpart by
\[
 \delta(p,q)=d-r(p)-r(q),\qquad h(p,q)=\delta(p,q)/d.
\]
A negative gap gives an edge in both graphs. For disjoint closed discs the positive gap is their Euclidean set distance. Relative gaps are invariant under similarities; absolute gaps require a choice of scale. Throughout, the smallest radius is one. We ask how closely missing edges can approach contact in each sense.

\newpage
\section{A $35$-edge configuration $K_9-K_2$}

\begin{proposition}
There exist nine distinct points in the plane whose sphere-of-influence graph, in both conventions, has exactly $35$ edges.
\end{proposition}
\begin{proof}[Construction and numerical certificate]
The certificate is the following nine discs, the pair $(2,7)$ is the only one whose discs are disjoint. Figure~\ref{fig:35} shows this configuration.

\[
\begin{array}{c|r|r|r}
 i & x_i & y_i & r_i\\\hline
 1         &                0            &             0         &                1         \\
   2   &                      1         &                0     &                    1        \\
   3   &    0.57691495879999999   &    0.93052730890000002   &     1.0172853063860468        \\
   4   &   -0.44030170889999998   &    0.91871013739999996   &     1.0172853063860468        \\
   5  &      8643.4141055794007   &     3503.7384992248999   &     9325.6369778835233        \\
   6  &      1223.2272007741999   &     9398.2089943235005   &     9476.4822749805626        \\
   7  &     -7513.2332320072001   &     5664.3590305347998   &     9408.3268372353596        \\
   8  &     -8485.1432712440001   &       -3943.4072795436    &    9356.7030515086208        \\
   9  &      414.88117764690003   &       -8444.3784041698    &    8454.5150222836364
\end{array}
\]
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{35.png}
\caption{The $35$-edge configuration of Proposition~3. Left: the whole configuration; the orange circles mark the discs of smallest radius. Right: the same window around the tiny discs, with the arcs of the large discs clipped to the window. Dashed red segment joins the nonadjacent pair.}
\label{fig:35}
\end{figure}

\newpage
\section{A $34$-edge configuration $K_9-2K_2$}

\begin{proposition}
There exist nine distinct points in the plane whose sphere-of-influence graph, in both conventions, has exactly $34$ edges, the two nonedges being disjoint.
\end{proposition}
\begin{proof}[Construction and numerical certificate]
The certificate is the following nine discs, written in units of the smallest radius. Each radius is the distance to the nearest other centre, exactly as the definition requires, and all $36$ pairs were tested by integer arithmetic on the coordinates scaled by $10^{10}$: the two pairs $(2,8)$ and $(4,7)$ are the only ones whose discs are disjoint.
\[
\begin{array}{c|r|r|r}
 i & x_i & y_i & r_i\\\hline
 1 & 0.0086954381 & -0.0081461336 & 0.0000797630025\\
 2 & 0.0087756590 & -0.0081465255 & 0.0000800571323\\
 3 & 0.0087355932 & -0.0080772155 & 0.0000797630025\\
 4 & 1.0000000000 & -0.2224698072 & 1.0141302497\\
 5 & 0.0394770343 & -0.5810556958 & 0.5737312017\\
 6 & -0.6061061260 & -0.3195826092 & 0.6891778864\\
 7 & 0.0086543758 & -0.0080770964 & 0.0000803258829\\
 8 & -0.7283320087 & 0.6840092285 & 1.0110056439\\
 9 & 0.2601000344 & 0.4715458547 & 0.5415001124
\end{array}
\]
The construction continues the shape of Theorem~1: four tiny discs, of radius of order $10^{-4}$, sit in the central gap, six discs of radius of order one form the outer ring, and the outer centres have moved off the regular hexagon. The smallest radius is two orders of magnitude smaller than in the hexagonal family at the parameter values considered above, which is what allows one of the three diameter pairs to overlap. The two gaps are
\[
 \delta(2,8)=5.58823\cdot10^{-5},\qquad \delta(4,7)=5.28917\cdot10^{-5},
\]
whose relative size is $H\approx5\cdot10^{-5}$. Both gaps being small and comparable, the configuration is a natural starting point for closing the remaining two edges.
\end{proof}
Figure~\ref{fig:34} shows this configuration.

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{best_abra.png}
\caption{The $34$-edge configuration of Proposition~2. Left: the whole configuration; the orange circles mark the discs of smallest radius. Right: the same window $[-1.7,1.7]^2$ around the tiny discs, with the arcs of the large discs clipped to the window. Dashed red segments join the two nonadjacent pairs.}
\label{fig:34}
\end{figure}

\newpage
\section{An exact one-parameter construction for $K_9-3K_2$}
Put $a=1/\sqrt3$ and take the inner points to be
\[
 P_1=(-1/2,-a/2),\quad P_2=(1/2,-a/2),\quad P_3=(0,a).
\]
They form an equilateral triangle of side one centred at the origin. For $k=0,\ldots,5$ set
\[
 u_k=(\cos(k\pi/3),\sin(k\pi/3)),\qquad Q_k=Ru_k.
\]
Indices of outer points are read modulo six. The orientation matters: the projections of the inner points onto each $u_k$ are $-1/2,0,1/2$ in some order.

\begin{theorem}
For every $R>R_*:=2+2\sqrt6/3$, the nine points above realize $K_9-3K_2$ in both conventions. The only nonedges are $Q_kQ_{k+3}$ for $k=0,1,2$. The inner radii are one and the outer radii are all
\[
 \rho=\sqrt{R^2-R+1/3}.
\]
\end{theorem}
\begin{proof}
The three squared distances from any outer point to the triangle are $R^2-R+1/3$, $R^2+1/3$ and $R^2+R+1/3$. Since $1<\rho<R$ and the shortest outer chord has length $R$, the asserted radii follow directly from the nearest-neighbour definition.

The three inner pairs are edges. For the eighteen mixed pairs, put $D=\sqrt{R^2+R+1/3}$. Completing the square gives
\[
 D=\sqrt{(R+1/2)^2+1/12}>R+1/2,\qquad
 \rho=\sqrt{(R-1/2)^2+1/12}>R-1/2.
\]
Hence $D-\rho=2R/(D+\rho)<1$. Even the most distant mixed pair overlaps strictly.

The outer chord lengths are $R,\sqrt3R,2R$, with multiplicities six, six and three. The first twelve pairs overlap because
\[
 4\rho^2-3R^2=R^2-4R+4/3>0.
\]
The three diameters exceed $2\rho$. Thus there are $3+18+12=33$ edges and no tangencies.
\end{proof}

\begin{figure}[p]
\centering
\includegraphics[width=\linewidth,height=.84\textheight,keepaspectratio]{geometry.png}
\caption{The construction of Theorem~1 at three scales. Left: the full configuration. Right: the same fixed window $[-1.72,1.72]^2$ in units of the inner radius. Blue curves are outer boundaries; orange circles have radius one. The pale hexagon is the limiting region, not the exact finite-$R$ boundary. The dots mark centres.}
\label{fig:zoom}
\end{figure}

\section{The three gaps}
Each missing edge has the same absolute gap $\Delta$ and relative gap $H$:
\begin{align*}
 \Delta(R)&=2(R-\rho)=\frac{2R-2/3}{R+\rho},\\
 H(R)&=\frac{\Delta(R)}{2R}=1-\sqrt{1-1/R+1/(3R^2)}.
\end{align*}
Since $R-1/2<\rho<R$, we have $0<H(R)<1/(2R)$. In particular, for every $\varepsilon>0$, choosing
\[
 R>\max\{R_*,1/(2\varepsilon)\}
\]
makes all three relative gaps smaller than $\varepsilon$. In contrast,
\[
 \Delta(R)=1-\frac{1}{12R}+O(R^{-2})\longrightarrow 1.
\]
The apparent improvement is a change of scale, not convergence to contact. Meanwhile the smallest overlap among mixed pairs, $1+\rho-D$, tends to zero from above. Thus even some genuine edges become difficult to distinguish visually from tangencies. Figure~\ref{fig:gap} shows the two regimes: the relative gap decays like $1/(2R)$, and it decays faster once the diameter pairs are shortened by an outward displacement of the corresponding centres.

\begin{figure}[ht]
\centering
\includegraphics[width=.78\linewidth]{hibaaszimptotika.png}
\caption{Relative gap of a diameter pair as a function of the outer radius $R$, for the exactly hexagonal construction and for centres displaced by $\sqrt3/2$. The dotted line is $\Delta/(2R)=1/(12R)$, the leading term of the hexagonal case.}
\label{fig:gap}
\end{figure}

\section{The hexagon at the centre}
Figure~\ref{fig:zoom} suggests two different limits. In a full view the inner triangle shrinks to a point relative to the outer configuration. In a fixed central window the triangle does not move; instead the outer circles flatten into lines.

\begin{proposition}
The six outer boundaries converge locally to three pairs of parallel lines. The closure of the central component outside the six closed outer discs converges in Hausdorff distance to the regular hexagon
\[
 K=\{x\in\R^2: |u_k\cdot x|\le 1/2,\ k=0,1,2\}.
\]
Its inradius is $1/2$ and its side length and circumradius are both $1/\sqrt3$. The inner centres occupy alternate vertices.
\end{proposition}
\begin{proof}
Expanding $\norm{x-Ru_k}^2=\rho^2$ gives the exact identity
\[
 u_k\cdot x=\frac12+\frac{\norm{x}^2-1/3}{2R}.
\]
In coordinates $x=su_k+tv_k$ with $v_k$ a perpendicular unit vector, the near branch is
\[
 s=R-\sqrt{\rho^2-t^2}=\frac12+\frac{t^2-1/12}{2R}+O(R^{-2})
\]
uniformly for bounded $t$. Its slope $t/\sqrt{\rho^2-t^2}$ tends uniformly to zero there. The opposite branch from $Q_{k+3}$ tends to $s=-1/2$.

For a direct bound on the central region, let $C_R$ denote the closure in the statement. On $\norm{x}=a$ one has $\max_k u_k\cdot x\ge a\cos(\pi/6)=1/2$. Thus the six closed discs cover that entire circumference, trapping the central component inside it. The boundary identity, with the exterior inequality $\le$, now gives $C_R\subseteq K$. Conversely, $u_k\cdot x<1/2-1/(6R)$ for every $k$ is sufficient to be strictly outside all outer discs. This convex open set contains the origin. Taking closures yields
\[
 (1-1/(3R))K\subseteq C_R\subseteq K,
 \qquad d_{\rm H}(C_R,K)\le\frac{1}{3\sqrt3 R}.
\]
The dimensions and vertex positions follow by intersecting adjacent limiting lines.
\end{proof}
The word ``central'' refers only to the six outer discs: the origin itself lies strictly inside all three unit discs.

\section{Can a deformation remove the absolute gaps?}
For two outer points at radius $R$ separated by angle $\pi-\theta$, the chord is $2R-R\theta^2/4+O(R\theta^4)$. An angular change of order $R^{-1/2}$ might therefore seem sufficient to compensate for a constant gap. The nearest-neighbour constraints on all six points rule out this mechanism.

\begin{theorem}
Keep the inner triangle fixed as above. Let six arbitrary outer centres $X_i$ have $m=\min_i\norm{X_i}\to\infty$, and suppose every outer vertex remains adjacent to all three inner vertices, even if tangencies are allowed. Label the outer points in cyclic order. For each of the three opposite pairs,
\[
 \delta(X_i,X_{i+3})\ge \sqrt3/2-O(m^{-1}).
\]
In particular, the maximum absolute gap cannot tend to zero under these hypotheses.
\end{theorem}
\begin{proof}
Write $X_i=T_i w_i$ with $w_i$ a unit vector. For large $m$ the inner radii are one. Mixed adjacency and the triangle inequality imply $r(X_i)\ge T_i-a-1$. Put $c=a+1$. For two outer centres of lengths $T\ge S$ and smaller angular separation $\alpha$, their distance is at least $T-c$ by the definition of influence radius. Squaring gives
\[
 \cos\alpha\le \frac{S}{2T}+\frac{c}{S}-\frac{c^2}{2TS}\le\frac12+\frac{c}{m}.
\]
Each cyclic angular gap is therefore at least $\pi/3-O(m^{-1})$. Since the six gaps sum to $2\pi$, each is also at most $\pi/3+O(m^{-1})$. Thus $w_{i+3}=-w_i+O(m^{-1})$. For opposite points of lengths $T\ge S$, the same cosine bound applied to adjacent points also implies adjacent lengths differ by a factor $1+O(m^{-1})$: indeed $S/T\ge 2\cos\alpha-2c/m$ for adjacent lengths ordered this way. Chaining at most five comparisons from the shortest centre shows all lengths are $O(m)$. Consequently the opposite chord has length $T+S-O(m^{-1})$ by the cosine law.

Let $b(w)=\max_j w\cdot P_j$. Uniform expansion of the three inner distances gives
\[
 r(Tw)\le\min_j\norm{Tw-P_j}=T-b(w)+O(m^{-1}).
\]
Since $b$ is $a$-Lipschitz, subtraction for the opposite pair gives a gap at least $b(w)+b(-w)-O(m^{-1})$. The sum is the projected width of the unit equilateral triangle. Its minimum is $\sqrt3/2$: the three unoriented side directions are spaced by $\pi/3$, so some side projects to length at least $\cos(\pi/6)$. Equality occurs for a projection perpendicular to one side.
\end{proof}

\end{document}